\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=26mm,headheight=23pt,headsep=8mm,footskip=14mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,microtype,array}
\usepackage{xcolor,fancyhdr}
\usepackage[hypertexnames=false,unicode]{hyperref}
\definecolor{darkink}{HTML}{142E42}
\definecolor{tealink}{HTML}{00665F}
\definecolor{slateink}{HTML}{415C70}
\definecolor{lightrule}{HTML}{A9BDBE}
\colorlet{navy}{darkink}\colorlet{ink}{darkink}
\colorlet{greenblue}{tealink}\colorlet{accent}{tealink}
\colorlet{hair}{lightrule}\colorlet{rulec}{lightrule}
\colorlet{muted}{slateink}\colorlet{soft}{slateink}
\definecolor{rust}{HTML}{983D21}
\allowdisplaybreaks[2]
\hypersetup{pdfauthor={Qizheng Duan},pdftitle={Sharp thresholds for cardinal interpolation by box splines},pdfsubject={Preprint, 3 January 2027},pdfkeywords={Box splines, cardinal interpolation, unimodular matrices, regular matroids},colorlinks=true,urlcolor=tealink,citecolor=tealink,linkcolor=tealink,hypertexnames=false}
\newtheoremstyle{deep}{7pt}{7pt}{\itshape}{}{\color{navy}\normalfont\bfseries}{.}{.45em}{}
\theoremstyle{deep}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\EE}{\mathbb E}

\newcommand{\ind}{\mathbf 1}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\mname}[1]{{\small\texttt{#1}}}
\newcommand{\barhead}[1]{\smallskip\noindent{\color{greenblue}\sffamily\bfseries#1.}\enspace}
\newcommand{\dir}{\mathcal A}

\newcommand{\ch}{\mathcal H}

\newcommand{\symb}{P}
\newcommand{\FF}{\mathbb F}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\one}{\mathbf 1}
\newcommand{\calR}{\mathcal R}
\newcommand{\calY}{\mathcal Y}
\newcommand{\calU}{\mathcal U}
\newcommand{\calD}{\mathcal D}

\newcommand{\FK}{\mathbb Q(\sqrt2)}

\makeatletter
\renewcommand{\l@part}[2]{\addvspace{5pt}\noindent{\sffamily\bfseries #1}\hfill\textbf{#2}\par\nobreak}
\renewcommand{\l@section}{\@dottedtocline{1}{0.6em}{1.9em}}
\makeatother
\newcommand{\unithead}[2]{\par\addvspace{10pt}\phantomsection
\addcontentsline{toc}{part}{#1. #2}
\noindent{\sffamily\bfseries\small\color{tealink}\MakeUppercase{Part #1}}\par
\nobreak\noindent{\color{darkink}\fontsize{16}{19}\selectfont\bfseries #2}\par\nobreak\smallskip}
\newcommand{\reviewhead}{%
\thispagestyle{titlepage}%
\noindent{\sffamily\small\bfseries\color{tealink}\MakeUppercase{Approximation theory}}\hfill
{\sffamily\small\color{slateink}Working paper}\par
\vspace{3pt}\noindent{\color{tealink}\rule{\linewidth}{0.72pt}}\par\vspace{6pt}
{\raggedright\color{darkink}\fontsize{20}{23.5}\selectfont\bfseries\noindent Sharp thresholds for cardinal\\interpolation by box splines\par}
\vspace{6pt}
\noindent{\sffamily\bfseries\color{darkink}Qizheng Duan}\hfill
{\sffamily\footnotesize \href{https://orcid.org/0009-0000-9292-3790}{ORCID 0009-0000-9292-3790}}\par
\vspace{1pt}
\noindent{\small School of Future Technology, University of Science and Technology of China\\
Hefei, Anhui 230026, China\enspace $\cdot$\enspace
\href{mailto:duanqizheng@mail.ustc.edu.cn}{\nolinkurl{duanqizheng@mail.ustc.edu.cn}}}\par
\vspace{7pt}\noindent{\color{lightrule}\rule{\linewidth}{0.5pt}}\par\vspace{3pt}
\begingroup\small
\noindent\textsf{\bfseries\color{tealink}Abstract.}\enspace
For a continuous centered integer box spline with linearly
independent integer translates, how few columns suffice for unique
bounded cardinal interpolation to fail? Counting columns with multiplicity,
we find no obstruction in dimensions one and two. The threshold is $21$
in dimension three, $17$ in dimension four and $d+5$ in every dimension
$d\ge5$. There are three extremal classes in dimension three and four in
dimension four. In higher dimensions the extremizers are precisely the
series extensions of the regular matroid $R_{10}$. We also characterize
the multiplicity parities that force positivity on a fixed unimodular
support and give sharp positive lower bounds for nonsingular symbols
through excess six. The proof combines projection of column lists, exact
sample recurrences and positivity certificates on the full frequency torus.
\par\medskip\noindent\textsf{\bfseries\color{tealink}Keywords.}\enspace Box splines, cardinal interpolation, unimodular matrices, regular matroids.\par
\smallskip\noindent\href{https://github.com/DamienHarry/root-splines/tree/v1.1.0}{\sffamily\footnotesize Verification materials\enspace $\cdot$\enspace root-splines \enspace v1.1.0}\par
\endgroup\medskip}
\renewcommand{\headrule}{\hbox to\headwidth{\color{lightrule}\leaders\hrule height .45pt\hfill}}
\fancypagestyle{titlepage}{\fancyhead{}\renewcommand{\headrule}{}}
\begin{document}
\reviewhead
\begingroup\small
\renewcommand{\contentsname}{Contents}
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\clearpage
\unithead{I}{Independence, parity and the three-dimensional threshold}
\section{The smallest dimension and the first column threshold}
The first failure of interpolation depends on which size is held fixed.
Minimizing dimension first gives three dimensions and twenty-one columns.
Minimizing the number of columns first gives ten columns in dimension five.
Theorem~\ref{thm:table} gives the threshold for every dimension. We begin
with the low-dimensional argument and the role of parity.

Let $A$ be a spanning list of nonzero columns of $\ZZ^d$. Repetitions
are allowed. The centered box spline $M$ is the density of
$\sum_{a\in A} U_a a$ with independent uniforms on $[-1/2,1/2]$,
one for each occurrence. We work with lists for which the density is
continuous. A column sign change has no effect, and a zero column
could simply be deleted. Two lists are equivalent up to left
multiplication by $\mathrm{GL}_d(\ZZ)$, column signs and permutations.

We ask whether independence of integer translates, for \emph{arbitrary}
real coefficient arrays in the locally finite sum
\[
 f_c(y)=\sum_{k\in\ZZ^d} c_k M(y-k),
\]
ensures unique interpolation of bounded data by bounded splines of
this form. The question appears in de Boor, H\"ollig and Riemenschneider
\cite[p.~256]{var}, see also \cite{conv}. A public five-dimensional
counterexample appears in Kravatskiy's note \cite{akr}. The questions here
concern the minimum dimension, the sharp column count in that dimension,
and the structure of the obstruction.

\begin{thm}\label{thm:sharp}
The least dimension with independent shifts and nonunique bounded
interpolation is three. In dimension three the least number of columns
is 21. All examples attaining both minima consist of
$\mathbf 1=(1,1,1)$ and $e_1,e_2,e_3$ with the following respective
multiplicities, up to equivalence.
\[
             (1,5,7,8),\qquad(1,6,6,8),\qquad(1,6,7,7).
\]
\end{thm}
This is a lexicographic minimum. The restriction to dimension three
in the column bound is essential. For example \cite{akr} has ten columns
in dimension five.

Identify equivalent signs, keeping a set $\dir$ of distinct directions
and multiplicities $m_a$. A circuit means a minimally dependent subset
of $\dir$. A list is unimodular if every basis selected from it has
determinant of absolute value one. Its cardinal symbol in turns is
\[
 \symb(x)=\sum_{k\in\ZZ^d}M(k)e^{2\pi i k\cdot x}.
\]
It is a real even trigonometric polynomial. Define
$S(t)=\sin(\pi t)/(\pi t)$ with $S(0)=1$.

\begin{thm}\label{thm:parity}
Fix a unimodular support $\dir$ and parities $p_a\in\{0,1\}$. The symbol
is everywhere positive for \emph{every} choice of positive multiplicities
$m_a\equiv p_a\bmod2$ giving a continuous density if and only if
each direction on any circuit of size at least four has even parity.
If this condition fails, some fixed frequency has negative symbol along
a sequence of such assignments with every multiplicity growing linearly.
\end{thm}
The quantifier over a parity class matters. On the four-direction
support in Theorem~\ref{thm:sharp}, one copy of each direction has positive
symbol. Theorem~\ref{thm:parity} allows another all-odd assignment to fail.
A related example is the complete graph with equal edge multiplicities.
The type-$A$ result in the companion study
\href{https://github.com/DamienHarry/root-splines/blob/v1.1.0/papers/root-polynomial.pdf}{\emph{Positivity and high-rank minima of the root-system $R$-polynomial}}
gives positivity there, even when unequal choices in the same parity
class fail. We do not need that result here.

\section{Algebra of the sample operator}\label{sec:sample}
We include the elementary reductions to specify precisely what our
certificates establish. Write
$H_y(z)=\sum_j M(y-j)z^j$ as a Laurent polynomial. For
$z=\exp(2\pi i w)$ coordinatewise with $w\in\CC^d$, integration over
a unit cube and unfolding gives
\begin{equation}\label{eq:unfold}
 \int_{[0,1]^d}H_y(z)e^{-2\pi i(w+k)\cdot y}\,dy
   =\prod_{a\in\dir} S(a\cdot(w+k))^{m_a}\qquad(k\in\ZZ^d).
\end{equation}
If a basis has determinant of absolute value greater than one, take
$w\in\RR^d\setminus\ZZ^d$ whose dot products with that basis are integral.
For every integral $k$ at least one of those dot products with $w+k$
is a nonzero integer. All Fourier coefficients of the continuous periodic
function $H_y(z)e^{-2\pi i w\cdot y}$ vanish. Its real coefficient
relation, taking real parts of $z^j$, is nontrivial.

Conversely let the list be unimodular. For $u\in\RR^d$, the polytope
\[
 \lfloor a\cdot u\rfloor\le a\cdot v\le\lceil a\cdot u\rceil,
 \qquad a\in\dir
\]
is nonempty and bounded. At any vertex, $d$ independent active rows
make it integral by unimodularity. Consequently there exists $k\in\ZZ^d$
with $|a\cdot(u+k)|<1$ for all $a$, taking $k$ to be the negative of
that vertex. Apply this to $u=\Re w$. The right side of \eqref{eq:unfold}
is nonzero for that $k$, since the complex zeros of $S$ are precisely the
nonzero integers.

Thus the family $H_y$ has no common zero in $(\CC^*)^d$. The weak
Nullstellensatz in the Laurent ring gives a finite identity
$\sum_r Q_r H_{y_r}=1$. One may equivalently add inverse variables
with equations $z_i u_i-1=0$. Substitute the commuting shifts
$T^j c(k)=c(k+j)$. The identity $H_y(T)c(k)=f_c(k+y)$ proves both
independence and recovery of $c$ by a fixed finite combination of values
of $f_c$. Bounded $f_c$ therefore have bounded $c$, and the converse
follows by compact support.

Periodizing the density gives the constant one by \eqref{eq:unfold}
at $w=0$ and Fourier uniqueness. Thus $P(0)=1$. If $P>0$, its smooth
periodic reciprocal has absolutely summable Fourier coefficients, by
integration by parts to order greater than $d$. Convolution with them
inverts the sample operator on bounded arrays. If $P$ is nonpositive
somewhere, it has a zero $x_*$ by continuity. Then
\begin{equation}\label{eq:cos}
 c_k=\cos(2\pi k\cdot x_*)
\end{equation}
gives a bounded continuous $f_c$ with all samples zero by the addition
formula and evenness. Independence gives $f_c\not\equiv0$ since $c_0=1$.
This proves the assertions about interpolation for all unimodular lists.

We will also use the following identity under absolute
convergence of the series.
\begin{equation}\label{eq:poisson}
 P(x)=\sum_{k\in\ZZ^d}\prod_{a\in\dir} S(a\cdot(x+k))^{m_a}.
\end{equation}
Indeed \eqref{eq:unfold} gives the Fourier series of a continuous
periodic function. Absolute convergence allows evaluation at $y=0$,
and evenness gives the stated sign convention.

\section{Which parity classes guarantee positivity?}
\subsection{A necessary condition}
Let an odd direction $v$ lie in a circuit of size at least four.
Extend the other circuit directions to a basis chosen from the support.
In these coordinates the basis is standard, every column has entries
$0,\pm1$ by Cramer's rule, and $v$ has at least three nonzero entries.
The hyperplane $v\cdot x=1$ meets $(-1/2,1/2)^d$ at
$x=v/|\supp v|$. Choose a point of intersection avoiding the finitely
many other hyperplanes $a\cdot x\in\ZZ$ meeting this cube, $a\ne v$.
None contains the displayed hyperplane because directions are distinct.
A small transversal crossing changes the sign of the odd power at $v$
and no other sign. Hence on one side we can fix $x$ with
\[
 \prod_{a\notin\mathcal B}S(a\cdot x)^{p_a}<0,\quad
 \delta=\prod_{a\notin\mathcal B}|S(a\cdot x)|>0,\quad
 r=\max_i\frac{|x_i|}{1-|x_i|}<1
\]
where $\mathcal B$ is the chosen basis. Choose an integer $L\ge1$
with $r^{2L}<\delta^2$, and for $h\ge1$ set
\[
 m_a=\begin{cases}
       2Lh+p_a,&a\in\mathcal B,\\
       2h+p_a,&a\notin\mathcal B.
     \end{cases}
\]
Two copies of every basis vector ensure continuity.

Divide \eqref{eq:poisson} by the product of the unshifted basis factors,
which is positive. The term at zero is at most $-\delta^{2h+1}$.
For $k_i\ne0$ we have $|S(x_i+k_i)/S(x_i)|\le r/|k_i|$.
All other factors have modulus at most one. Consequently the other
terms have total absolute value at most
\[
 (1+4r^{2Lh})^d-1\le (5^d-1)r^{2Lh}.
\]
Here $\sum_{j\ge1}j^{-2Lh}\le2$. This proves absolute convergence
and is eventually smaller than $\delta^{2h+1}$. The resulting sign is
strictly negative, proving necessity.

\subsection{Splitting off a direction of odd multiplicity}
Assume no odd direction lies on a circuit of size at least four.
For an all-even support the basis estimate above applies with
$r\le1$ after reducing to the closed half-unit cube. All terms in
\eqref{eq:poisson} are nonnegative and the rounding argument in
Section~\ref{sec:sample} gives a strictly positive one.

Otherwise take an odd $v=e_0$ in a basis completed by $e_i$.
A nonbasis direction meeting coordinate 0 has support exactly $\{0,i\}$.
A larger support would give a forbidden fundamental circuit through
$v$. For each $i$ there can be at most one such direction, since the
two relative sign choices give a determinant of absolute value two.
Choose signs so these directions are $v-e_i$, $i\in I$.
A nonbasis direction missing coordinate 0 cannot meet $I$. Indeed,
if it met $i\in I$, replacing $e_i$ in the basis by $v-e_i$ would
give it nonzero coefficients at $v$, $v-e_i$ and some further basis
element. This would again give a forbidden circuit through $v$.

Thus the set $\{v\}\cup\{e_i,v-e_i:i\in I\}$ is a direct factor on
separate coordinates. Repeat in its complement. The densities and
the symbols factor as products. The factors with $|I|=0,1$ have
positive symbols by the one- and two-dimensional results
\cite[Theorem 4 and preceding discussion]{biv}. A direct proof is
also given in Appendix~\ref{app:tri}. If $|I|\ge2$, the four columns
$e_i,v-e_i,e_j,v-e_j$ form a circuit for $i\ne j$, so only $v$ can
have odd multiplicity in that block.

\subsection{A block of triangles with a common edge}
Let $v$ occur $q$ times, with $q$ odd. Let the pair indexed by $i$
have multiplicities $2b_i,2c_i$. By simultaneous negation take the
frequency of $v$ to be $x\in[0,1/2]$, and denote the others along
$e_i$ by $y_i$. The block symbol is
\begin{equation}\label{eq:block}
 \sum_{k\in\ZZ}S(x+k)^q\prod_{i\in I}C_i(k),\quad
 C_i(k)=\sum_{m\in\ZZ}S(y_i+m)^{2b_i}S(x-y_i+k-m)^{2c_i}.
\end{equation}
Each $C_i$ is a convolution of two nonnegative summable sequences,
so is bounded and summable. As $I$ is nonempty, this proves absolute
convergence even for $q=1$ and justifies \eqref{eq:poisson}.

Both sequences in each convolution are layer integrals of indicators
of their positive superlevel sets. Each nonempty such set for
$S(\alpha+m)^{2b}$ is an integer interval with midpoint strictly
within $1/2$ of $-\alpha$. This follows from constant numerator
magnitude and the denominator $|\alpha+m|^{2b}$, or the unit atom
for integral $\alpha$. In taking the integer points of an open
interval each endpoint loses a length in $(0,1]$. For two such
intervals the convolution is symmetric and decreases weakly with
distance from the sum of the midpoints, by counting their overlap.
That sum is a half-integer in $(-x-1,-x+1)$, hence between $-3/2$
and $1/2$. Integrating the layers shows
\[
 C_i(k)\ge C_i(k+1)\ (k\ge0),\qquad C_i(k)\ge C_i(k-1)\ (k\le-1).
\]
Also $C_i(0)>0$. If either argument is integral, use its unit atom.
When both are integral their sum is $x=0$, and their atoms match.
Otherwise every summand at zero is positive.

At $x=0$ only $k=0$ contributes. For $0<x\le1/2$ pair $(2j,2j+1)$
and $(-2j-1,-2j-2)$ for $j\ge0$. In each pair the first sinc is
positive, the second negative, and the first has greater magnitude.
The nonnegative weights decrease weakly. In particular the pair
containing zero is strictly positive. This proves
Theorem~\ref{thm:parity}.

As a consequence, all positive multiplicities giving continuous
densities work on a fixed support precisely when it splits into
blocks of rank at most two. Indeed, if no long circuit occurs,
apply the decomposition with all parities odd. A block with two or
more triangles would have a four-circuit. The converse follows by
taking products. In particular failure requires at least dimension
three and at least four distinct directions.

\section{Three dimensions and an exact obstruction}
Let $B_j$ be the centered univariate density of a sum of $j$ uniforms.
A spanning unimodular circuit in dimension three can be written
$e_1,e_2,e_3,\mathbf1$. Indeed, use three of the columns as basis.
Every coordinate of the fourth is nonzero and has absolute value
one. After changing signs the four columns add to zero. Every
permutation is realized by a lattice automorphism in this convention.
We may therefore sort the four multiplicities.
For $q$ diagonal copies and $n_j$ copies of $e_j$,
\begin{equation}\label{eq:density}
 M(y)=\int_{\RR}B_q(t)\prod_{j=1}^3 B_{n_j}(y_j-t)\,dt.
\end{equation}
For one copy of each direction the integral is a length of intersection
of intervals and hence continuous. Further convolutions preserve continuity.

\subsection{A 21-column witness}\label{sec:example}
Take $(q,n_1,n_2,n_3)=(1,6,7,7)$. In complex phase variables write
$\ch(z_1,z_2,z_3)=\sum_k M(k)z^k$. For $|z|=1$ and $q=1$,
\begin{align}
 \ch(z,z,z)&=\int_0^1\Re\left(\prod_{j=1}^3 V_{n_j}(u,z)\right)\,du,
 \label{eq:sample}\\
 V_n(u,z)&=\sum_{k=-\lfloor n/2\rfloor}^{\lfloor n/2\rfloor}
                       B_n(k-u/2)z^k.\notag
\end{align}
This follows by reflection and $u=2t$. The inclusion--exclusion formula
for the volume of a slice of a cube gives, for $0<u<1$,
\begin{equation}\label{eq:cardinal}
 B_n(k-u/2)=\frac{\sum_{0\le j\le n,\ 2k+n-2j>0}
   (-1)^j\binom nj(2k+n-2j-u)^{n-1}}{2^{n-1}(n-1)!}.
\end{equation}
In fact the distribution function of the sum of $n$ independent $[0,1]$
uniforms at $t$ is $\sum_j(-1)^j\binom nj(t-j)_+^n/n!$ by subtracting
the parts of the positive simplex beyond its unit faces. Differentiate
and center to obtain \eqref{eq:cardinal}.

Substitute $z=(-21+20i)/29$ into \eqref{eq:sample}, expand with
\eqref{eq:cardinal}, and replace each $u^a$ by $1/(a+1)$. The result is
\begin{equation}\label{eq:witness}
 \ch(z,z,z)=-\frac{307586371958022855391}{8845730470577281180483584}<0.
\end{equation}
This calculation can be reproduced with
\href{https://github.com/DamienHarry/root-splines/blob/v1.1.0/companion/Witness/check_witness.py}{\mname{companion/Witness/check\_witness.py}}. The formal proof independently integrates
the piecewise polynomials in Lean. Moving from 1 to this $z$ on the
unit circle gives a zero. Formula \eqref{eq:cos} uses that intermediate
zero, not the negative value itself.

\begin{figure}[ht]
\centering
\includegraphics[width=.94\linewidth]{symbol.pdf}
\caption{The diagonal symbol in turns for the 21-column witness.
The right panel enlarges the interval near half a turn. The exact
calculation at the marked point certifies the sign change.}
\end{figure}

\subsection{Reducing the supports}
For any full-rank unimodular list in dimension three, choose a lattice
basis from it. Every other column has entries $0,\pm1$. Two distinct
directions have different reductions modulo 2, since otherwise they
would extend to a basis of nonzero even determinant. Parallel columns
can differ only by sign. The additional supports can therefore only
be the three two-element sets and the three-element set.

If no triple support occurs, write pair directions as
$e_i-s_{ij}e_j$, $s_{ij}=\pm1$. If all three occur, the determinant
has magnitude $|1-s_{12}s_{23}s_{13}|$, forcing product one.
Coordinate sign changes make all present pairs differences, by fixing
signs along a forest. Identify $e_i=f_i-f_0$ in the zero-sum lattice
of four vertices, where $f_0,\ldots,f_3$ are the standard coordinate
vectors. Each direction is an edge.

If the triple occurs, change signs to make it $(1,1,1)$. A pair
direction must be a sum, since a difference together with the triple
and the remaining basis column has determinant of magnitude two.
All three sums cannot occur for the same determinant reason.
After permutation the possible pairs are $e_1+e_2,e_2+e_3$. Identify
$e_1,e_2,e_3$ with $f_0-f_1,f_1-f_2,f_2-f_3$. Again all directions
are edges. These maps are lattice isomorphisms since the edges of a
tree give a basis by removing leaves.

Three directions, or four directions consisting of a triangle and
one further independent coordinate, give products of factors of
dimension at most two, so have positive symbol. The only remaining
supports are the four-cycle of \eqref{eq:density}, $K_4$ minus one
edge, and $K_4$. These last two graphs have no bridges. To check
continuity, fix a spanning tree and integrate its parallelepiped
indicator over all remaining variables. Every tree face is crossed
transversally by a remaining edge. The event of lying on a face has
measure zero at every target, so dominated convergence applies.

\section{Proof of minimality by integer certificates}\label{sec:finite}
The remaining proof is finite. We describe the integer algorithms
in sufficient detail to reproduce the certificates from the dimension
and column bound alone. They are supplied in
\mname{companion/Witness}. No sampled frequency grid is used.

\subsection{A certificate on the full torus}
Suppose $|k_j|\le m_j$ for nonzero samples. Put $y_j=\tan(\pi x_j)$
and clear the positive factors $(1+y_j^2)^{m_j}$. The factor for a
frequency $k_j$ becomes the polynomial
\begin{equation}\label{eq:mobius}
     (1+i y_j)^{m_j+k_j}(1-i y_j)^{m_j-k_j}.
\end{equation}
Take the real part of the product, then sum against the sample weights.
Clear positive rational denominators. By simultaneous sign symmetry
take $y_1\ge0$ and handle all four sign choices for $y_2,y_3$.
On each resulting orthant use homogeneous coordinates $(a_j,b_j)\ge0$,
not simultaneously zero, $y_j=\pm a_j/b_j$. Homogenize to degree
$2m_j$ on the $j$th axis. This covers $b_j=0$ as well, since on
division by $\prod_j(a_j^2+b_j^2)^{m_j}$ the chart extends continuously
to the missing half-turns.

A coefficient array with all entries nonnegative and each of its eight
corner coefficients strictly positive certifies strict positivity.
At every point some corner monomial is positive. When this test fails,
split one axis of degree $D$ into two charts. On any univariate
coefficient slice $p$ the substitutions are
\[
 (1+s)^D p\big(s/(1+s)\big),\qquad p(1+s),\qquad 0\le s\le\infty.
\]
The charts cover the initial interval including both endpoints. They
act by integer Pascal additions. Repeat cyclically over the three
axes until all terminal arrays satisfy the test. Each reported depth
is the maximum number of such splits along one branch.

\subsection{The four-cycle}
By permutation symmetry it suffices to check
$1\le q\le n_1\le n_2\le n_3$ with $q+\sum_j n_j\le21$.
Take $m_j=\lfloor(n_j+q-1)/2\rfloor$ from the support and continuity.
Split the positive diagonal variable into pieces $t=(l+u)/2$,
$0\le l<q$, $0<u<1$, and combine the two signs of $t$ by taking
the real part as in \eqref{eq:sample}. The axial factors in
\eqref{eq:cardinal} replace $2k$ by $2k-l$. The diagonal factor
uses $B_q(-t)$, with $k=0$ and the same replacement. Multiply with
\eqref{eq:mobius}. The degree in $u$ is at most $N-4$, where
$N=q+n_1+n_2+n_3$. Integration uses integer moments
$\operatorname{lcm}(1,\ldots,N-3)/(a+1)$, $0\le a\le N-4$,
and checks the normalization at zero against the known common denominator.

Of the $359$ sorted quadruples with $N\le20$, all have certificates.
At $N=21$, 69 of the 72 have certificates. The other three have
the following exact negative values from the same integer polynomials.
Here $y=(\tan(\pi x_j))_{j=1}^3$.
\begin{center}
\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}ccc@{}}
\toprule
Multiplicities & $y$ & $P(x)$\\
\midrule
$(1,5,7,8)$ & $(2,5/2,5/2)$ & $-6253389360762359111/1150418276122937133312000$\\
$(1,6,6,8)$ & $(2,2,3)$ & $-20808938010233/536035500000000000$\\
$(1,6,7,7)$ & $(2,5/2,5/2)$ & $-300617347685047619/3541928190033673440000$\\
\bottomrule
\end{tabular}
\end{center}
The point in \eqref{eq:witness} is another choice for the last row,
with $y=(5/2,5/2,5/2)$. The three multiplicity multisets are distinct,
so these examples are inequivalent.

\subsection{The two graphs with more edges}\label{sec:graphs}
Write $v_e=f_i-f_j$ for an edge $e=ij$, $i<j$. Use the lattice
$\{k\in\ZZ^4:\sum k_i=0\}$ of covolume one in lattice coordinates.
Write $c=(c_e)$ for the multiplicities, $N=\sum c_e$, and $M_c$ for the
density or distribution. In a connected graph choose a spanning tree
$T$. For each tree edge let $L_e(x)$ be the sum of the coordinates on
the component containing $i$ after deleting $e$ from $T$, and put
$L_e=0$ for nontree edges. Thus $x=\sum_{e\in T}L_e(x)v_e$.
Write $M_{-e}^\pm(x)=M_{c-e}(x\pm v_e/2)$ for deletion of one copy.
In distributions the endpoint derivative and integration by parts in
each of the $N$ uniform variables give
\begin{align*}
 D_{v_e} M_c&=M_{-e}^+-M_{-e}^-,\\
 \operatorname{div}(xM_c)&=N M_c-\tfrac12\sum_e c_e(M_{-e}^++M_{-e}^-).
\end{align*}
Expanding the last divergence as $3M_c+\sum_{e\in T}L_e D_{v_e}M_c$
gives
\begin{equation}\label{eq:graph}
 2(N-3)M_c(x)=\sum_{e:c_e>0}
  \big[(c_e+2L_e(x))M_{-e}^+(x)+(c_e-2L_e(x))M_{-e}^-(x)\big].
\end{equation}

To evaluate the recurrence at a wall, average the limits from the
four rays $\delta_a=4 f_a-\sum_{i=0}^3 f_i$. Every nonempty proper
vertex subset has nonzero sum along every ray, so positive infinitesimal
perturbations avoid every half-integral cut plane. Disconnected
subproblems are supported on such planes and hence contribute zero
off them. Starting with tree indicators, \eqref{eq:graph} gives
polynomials off the planes with one-sided limits. At the continuous
top-level graph these limits all yield the desired value.

Use $K=2x$ and scale the average of limits by
$4\,2^{N-3}(N-3)!$. A child weight $w$ at $J$ for $c-e$ contributes
to its parent according to
\[
 \begin{array}{ll}
  K=J-v_e: & (c_e-\ind_{e\in T}+L_e(J))w,\\
  K=J+v_e: & (c_e-\ind_{e\in T}-L_e(J))w .
 \end{array}
\]
The two rules interchange under reflection of positions. Thus one may
store the combined weight of the pair $\{J,-J\}$, counting zero only
once, and use the real part of the frequency product at the end.
No symmetry of the individual one-sided perturbations is assumed.

Let $b(c)$ be the four vertex degrees modulo two, and take
$p=b(c_{\rm top})$. The desired top positions are even. Removing an
edge toggles exactly its two endpoints both in $K$ and in $b(c)$, so
only $K\equiv p+b(c)\pmod 2$ is required. At $N=3$ a connected
graph is a tree. In tree coordinates each even component of $K$ must
be zero and each odd one must be $-\operatorname{sgn} L_e(\delta_a)$
on ray $a$, by the open unit box after perturbation. This gives four
unit contributions. The sum of weights is checked at every stage
against $4\,2^{N-3}(N-3)!$, consistent with partition of unity.

Modulo vertex permutations enumerate all positive compositions of $N$
on every support of five or six edges. The total of orbit sizes for
each $N$ and number $d'$ of distinct edges must be
$\binom6{d'}\binom{N-1}{d'-1}$. Subproblems reuse permutations
preserving $p$, undoing each permutation before summation.
Omit one vertex of largest degree. For each remaining vertex of
degree $D$, a nonzero integer sample must have absolute coordinate
at most $\lfloor(D-1)/2\rfloor$ by continuity and support.
Apply \eqref{eq:mobius} to the three retained coordinates.
The program also verifies that every target graph is visited exactly once.

\subsection{Certificate totals}
The table counts only the positive cases. Four-direction rows use sorted
multiplicities. The other rows count graph orbits under vertex permutation.
\begin{center}\small
\begin{tabular}{@{}ccrrr@{}}
\toprule
Columns & Directions & Cases & Terminal arrays & Maximum depth\\
\midrule
$\le20$ &4&359&9\,528&9\\
$\le20$ &5&4\,056&95\,101&5\\
$\le20$ &6&1\,985&49\,641&4\\
$21$    &4&69&2\,019&9\\
$21$    &5&1\,245&29\,652&5\\
$21$    &6&738&18\,464&4\\
\bottomrule
\end{tabular}
\end{center}
The programs \mname{check\_minimum.py} and \mname{check\_graph.py}
perform these finite checks and terminate with an error if a chart
remains unresolved. Every frequency is included. Together with the
three explicit negative values and the reductions in
Section~\ref{sec:sample}, this proves Theorem~\ref{thm:sharp}.

\section{Two exact zeros on the diagonal half-circle}\label{sec:roots}
The example in Section~\ref{sec:example} allows an especially small
certificate for a nonperiodic kernel. Let $z=(1+i\sqrt w)/(1-i\sqrt w)$
with $w\ge0$ and $(q,n_1,n_2,n_3)=(1,6,7,7)$. Substitution in
\eqref{eq:sample} gives
\begin{equation}\label{eq:diag}
 \ch(z,z,z)=\frac{\sum_{j=0}^9 a_j w^j}{a_0(1+w)^9}.
\end{equation}
The following integers are obtained by taking terms of total degree
$2j$ in the three-variable numerator in \eqref{eq:mobius} and cancelling
a common factor. They can also be checked by evaluating
\eqref{eq:sample} at ten distinct rational $w$, since the numerator
degree is at most nine.
\begin{center}\small
\begin{tabular}{rr@{\hspace{13mm}}rr}
\toprule
$j$ & $a_j$ & $j$ & $a_j$\\
\midrule
0&76218734592000 & 5&$-5923586972160$\\
1&317578060800000& 6&$-15190378664448$\\
2&521463175833600& 7&$-2031866337488$\\
3&412181036467200& 8&337886514848\\
4&139005597519360& 9&30944346469\\
\bottomrule
\end{tabular}
\end{center}
The witness \eqref{eq:witness} corresponds to $w=25/4$.
The numerator has signs $+,-,-,+$ at $4,41/10,13/2,7$, respectively.
There are exactly two sign variations in its coefficients, so by
Descartes' rule it has one simple root in each of
$(4,41/10)$ and $(13/2,7)$ and no other positive root.

Neither zero can occur at a root of unity. Indeed the diagonal Laurent
polynomial has rational coefficients by \eqref{eq:sample}.
If it had a zero at a root of order $m\ge3$, a cyclotomic conjugate
would give a zero at $\exp(2\pi i/m)$. That would have
$w=\tan^2(\pi/m)\le3$. The phases $1,-1$ are excluded directly by
$a_0,a_9>0$. Thus either exact algebraic root in the intervals above
gives via \eqref{eq:cos} a real bounded sampling kernel whose coefficients
have no finite period along the coordinate axes.

\section{Which assertions are verified in Lean?}
The public declaration \mname{BoxCounter.sharp\_three\_dimensional}
in \href{https://github.com/DamienHarry/root-splines/blob/v1.1.0/Lean/Spline/SharpResult.lean}{\mname{Lean/Spline/SharpResult.lean}} proves the existence result
for $(1,6,7,7)$. Its statement includes the unit-cube law tested against
all continuous real functions, continuity and confinement, mass one,
arbitrary-array independence, the sample at zero frequency, the exact
negative value \eqref{eq:witness}, a zero, and a bounded nonzero
continuous real synthesis vanishing on the lattice. A second declaration,
\mname{BoxCounter.three\_dimensional}, handles $(1,7,7,7)$.
Both proofs use direct analytic arguments for independence.

The parity theorem and minimality are separate mathematical proofs.
The minimality check uses the finite programs described above. A
second program checks orbit counts by Burnside's formula, moments by
rational polynomial interpolation, and selected graph samples by
finite differences of lattice counts. These comparisons supplement
the complete integer runs. The two-zero calculation is reproduced by
\mname{exact/diagonal.py}. These parts are not formalized in Lean.

\par\bigskip
\unithead{II}{Projection, classification and sharp spectral bounds}
\section{The thresholds in all dimensions}\label{sec:all}
Let $X$ be a list of $N$ nonzero columns spanning $\RR^d$, with entries
in $\ZZ^d$. Its centered box spline $M_X$ is the density of the image of
the uniform probability law on $[-1/2,1/2]^N$ under $X$. We require a
continuous density and independent integer translates. Lists are identified
up to $\GL_d(\ZZ)$, individual column signs and permutations. The order
of a repeated direction counts toward $N$. Write
\[
 c=N-d,\qquad P_X(z)=\sum_{k\in\ZZ^d}M_X(k)z^k,\qquad
 z^k=\prod_j z_j^{k_j},\quad |z_j|=1.
\]
We call $c$ the excess and a list \emph{singular} if $P_X$ vanishes
somewhere on this torus. The symbol is real by symmetry, and $P_X(1)=1$.
Section~\ref{sec:sample} proves that the independence condition is equivalent
to unimodularity and that singularity is equivalent to failure of
unique bounded cardinal interpolation.

\begin{thm}\label{thm:table}
The least column count for singularity is given below. Infinity means
that singularity is impossible.
\[
\begin{array}{c@{\qquad}ccccc}
\toprule
d&1&2&3&4&d\ge5\\
\midrule
N_{\min}(d)&\infty&\infty&21&17&d+5\\
\bottomrule
\end{array}
\]
The least count over all dimensions is ten. Up to equivalence exactly
one ten-column list is singular. It has dimension five.
\end{thm}
Theorem~\ref{thm:sharp} supplies the result through dimension three,
using the bivariate theorem of de Boor, H\"ollig and Riemenschneider
\cite{biv}. The ten-column example and its alternating zero are due to
Kravatskiy~\cite{akr}. To prove minimality and uniqueness we now vary
dimension at fixed excess, and return separately to dimension four.
\barhead{Extremizers}
In dimensions three and four the extremizers have the directions
$\one,e_1,\ldots,e_d$. Their multiplicities in that order are
\[
\begin{array}{c@{\quad}l}
d=3 &(1,5,7,8),\quad(1,6,6,8),\quad(1,6,7,7),\\[2pt]
d=4 &(1,3,3,4,6),\quad(1,3,3,5,5),\quad(1,3,4,4,5),\quad(1,4,4,4,4).
\end{array}
\]
With indices modulo five define
\begin{equation}\label{eq:ten}
 \calR=[I_5\mid D],\qquad D_j=e_{j-1}-e_j+e_{j+1}.
\end{equation}
This represents $R_{10}$, also described by the all-negative signing
of $K_5$ \cite{Pivotto}. A \emph{series split} of $v$ replaces that
column by $(v,1)$ and $(0,1)$ and appends a zero coordinate to all other
columns. A series extension means any finite sequence of such splits,
possibly empty. Define $\calY$ by splitting one column of $\calR$ and
then duplicating the new $(0,1)$. Write $\calU=[1\;\;1]$, the list
giving the one-dimensional tent.

\begin{thm}\label{thm:excess}
For $c\le6$ the symbol is everywhere nonnegative. The complete list of
singular cases is given by series extensions of
\[
\begin{array}{cl}
 c=5&\calR,\\
 c=6&\calY,\quad \calR\oplus\calU.
\end{array}
\]
In particular the extremizers of Theorem~\ref{thm:table} for $d\ge5$
are exactly the series extensions of $\calR$.
\end{thm}

\begin{thm}\label{thm:margin}
Among nonsingular lists the best lower bound for $P_X$, uniform in
dimension at each fixed excess, is
\begin{equation}\label{eq:gap}
\begin{array}{c@{\qquad}cccccc}
\toprule
c&1&2&3&4&5&6\\
\midrule
\min P_X&1&1/2&1/3&1/8&(7-\sqrt2)/60&1/48\\
\bottomrule
\end{array}
\end{equation}
All entries are attained. At $c=4,5,6$ the attaining lists are exactly
the series extensions of the two lists in \eqref{eq:tight} below and
of $\calR$ with a single column duplicated, respectively.
\end{thm}
On square-summable coefficient arrays the sample map is a convolution
with Fourier multiplier $P_X$. Thus the reciprocals in \eqref{eq:gap}
are the best uniform bounds for its inverse operator norm, by Plancherel
and continuity. Singularities at isolated frequencies still preclude a
bounded inverse on this space. The explicit bounded null arrays live
in $\ell^\infty$.

\section{Projection and reduction}
\subsection{Cube formula}
A unimodular list has all its nonsingular $d$-rowed minors equal to
$\pm1$. In the coordinates of any basis it is $[I_d\mid A]$, and all
square minors of $A$ lie in $\{0,\pm1\}$ by adjoining identity columns.
We call such a block totally unimodular. A \emph{coloop} is a column
whose deletion lowers rank. There are no coloops exactly when each
row of $A$ is nonzero. In these coordinates,
\begin{equation}\label{eq:cube}
 M_X(u)=\int_{[-1/2,1/2]^c}\prod_{i=1}^d
 \ind_{\{|u_i-(At)_i|\le1/2\}}\,dt .
\end{equation}
This follows by conditioning on the last $c$ variables. Each boundary
has measure zero in $t$ at every fixed $u$ when all rows are nonzero.
Dominated convergence gives continuity, so the displayed formula
is pointwise. A coloop instead gives an independent uniform coordinate,
a factor which cannot have a continuous density since the complementary
density has positive mass. This justifies the no-coloop test and shows
that $c\ge1$. The samples are a probability vector, the law of
$\lfloor At+\one/2\rfloor$ with componentwise rounding. This also
proves $P_X(1)=1$.

The dual list $X^*$ is represented up to signs and order by
$[I_c\mid A^t]$. Complementary bases correspond by the minor formula
and taking the dual twice recovers the original equivalence class.
A loop is a zero column. Duality interchanges loops and coloops.
A list is simple if it has no loops or parallel columns.

\begin{lem}[Restriction and projection]\label{lem:projection}
If a rank-preserving restriction of $X^*$ is obtained by dropping
columns and the two primal lists have no coloops, the smaller primal
symbol is the restriction of $P_X$ to the characters trivial on the
corresponding dropped primal columns. In particular its minimum cannot
decrease. Zero columns can be erased from a primal list.
\end{lem}
\begin{proof}
Choose a dual basis retained by the restriction. In the complementary
primal coordinates each removed dual column corresponds to a basis
axis. Projecting off those axes removes the same rows of $A$. The law
in \eqref{eq:cube} projects to the law for the remaining rows. In the
generating function this sets the discarded variables to one. A column
which becomes zero multiplies the probability measure by a factor of
unit mass at zero.
\end{proof}

\subsection{Removing series pairs}
Two parallel columns of the dual correspond to a pair of primal
columns whose joint removal drops rank by one and whose individual
removal preserves rank. To see this, a dual circuit is a minimal
set meeting every primal basis, by complementation. The remaining
primal columns span a hyperplane. Complete a basis of that hyperplane
by one member of the pair. In those coordinates, after signs, the two
columns are $(0,1),(v,1)$ and all others have last coordinate zero.
Both complete the chosen basis, hence the unit last entries.

The last coordinate in the sample law rounds a single uniform
variable and is therefore zero almost surely. Lemma~\ref{lem:projection}
gives the stronger identity
\begin{equation}\label{eq:series}
 M_X(j,\ell)=\ind_{\ell=0}M_{X'}(j),\qquad
 P_X(z,w)=P_{X'}(z),
\end{equation}
where $X'$ keeps the projected column $v$. No surviving nonzero
column becomes a coloop since every individual deletion still spans
after projection. Unimodularity descends by adjoining the removed
basis column. If $v\ne0$, the excess is preserved. If $v=0$, remove
this zero column as well, reducing the excess by one. In the latter
case $X$ is a direct sum with $\calU$. The zero-dimensional empty
list has symbol one. Conversely the stated split preserves continuity
and unimodularity by the same basis description and adds one to both
$N$ and $d$.

Iteration reduces all questions about the range of $P$ to lists with
simple dual, called cores here, and possibly smaller excess. At fixed
$c$ the simple dual has at most $2^c-1$ columns since reduction modulo
two preserves all bases. The next sections make this finite reduction
effective without a bound on $d$.

\section{Exact samples from integer fixed points}\label{ii:sec:sample}
We give two short tests for a proposed sample row. They avoid any
assumption about how a finite table was produced. The first uses
trisection and applies directly to the integer samples themselves.
The second replaces them by a smaller state space in several of the
largest cases.

\subsection{Trisection}
Divide each centered unit interval into three equal intervals. Scaling
the density and using continuity gives the pointwise refinement
\begin{equation}\label{eq:tri}
 3^c M_X(k)=
 \sum_{\epsilon\in\{-1,0,1\}^N}M_X(3k-X\epsilon).
\end{equation}
View the right side divided by $3^c$ as a transfer on lattice measures.
Given a starting site $j$ and the $c$ digits $b$ for the columns of
$A$, exactly one choice of basis digits makes $j+X\epsilon$ divisible
by three. Thus the output site is
\[
 L_b(j)=\left\lfloor\frac{j+Ab+\one}{3}\right\rfloor,
 \qquad b\text{ uniform on }\{-1,0,1\}^c .
\]
This transition preserves total mass. For each row the random residue
of $(Ab)_i$ modulo three is uniform since the row contains a unit.
The rounding error then has mean zero. Each output coordinate is
nondecreasing in the corresponding input coordinate, so coupling with
the same $b$ gives
\begin{equation}\label{eq:coupling}
 \EE\norm{L_b(j)-L_b(j')}_1=\tfrac13\norm{j-j'}_1.
\end{equation}
No independence among rows is needed. Starting with any two finitely
supported stationary probabilities, iterate this coupling. The probability
of distinct sites is at most the expected distance and tends to zero.
Their marginals stay fixed, so they coincide.

Thus a nonnegative, finitely supported integer row $w$, of total $H>0$,
is an exact certificate of $M_X(k)=w(k)/H$ if it satisfies \eqref{eq:tri}.
It suffices to check at its positive sites since the transfer preserves
mass and all entries are nonnegative. Uniqueness was proved in an actual
column basis. The identity, normalization and conclusion transfer to
every unimodular coordinate frame. This matters when shortening the
widths in a certificate.

\subsection{A binary alternative}\label{sec:binary}
Let $x$ be uniform on $[0,1)^c$, $b$ an independent uniform binary
vector and $y=(x+b)/2$. The law of $y$ is that of $x$, while
$t=x-y$ is uniform on the centered cube. With $s=\lfloor Ax\rfloor$,
\[
 s'=\lfloor Ay\rfloor=\left\lfloor\frac{s+Ab}{2}\right\rfloor,\qquad
 \left\lfloor At+\frac{\one}{2}\right\rfloor=s-s'.
\]
For the second identity write $Ax=s+r$ and check either parity of
$s_i+(Ab)_i$, using $0\le r_i<1$. Uniform parity of each row gives
expected distance contraction by $1/2$ as in \eqref{eq:coupling}. In
particular the law of $s$ is characterized by this stationary equation.
For this law the symbol is simply
\begin{equation}\label{eq:binary}
                   P_X(z)=\EE\,z^{s-s'} .
\end{equation}
The trisection verifier in \mname{Columns} tries denominators $2^c c!$
and the binary verifier in \mname{Six} tries $6!$ for the state weights.
The input for an iteration and the rounding of trial weights can only
affect whether a certificate is found. Exact stationarity and total mass
are mandatory in both tests.

\section{Why the ten-column example touches zero}\label{sec:rten}
Map the cyclic basis vectors in \eqref{eq:ten} to
$p_{j,j+1}=e_j+e_{j+1}$, with the latter in a second copy of $\ZZ^5$.
The basis matrix has determinant of absolute value two by expanding
around the cycle. It identifies the original lattice with
\[
 L=\{x\in\ZZ^5:\textstyle\sum x_i\text{ is even}\}.
\]
The columns $D_j$ go to $p_{j-1,j+2}$ and hence we have all ten edges
$p_{ij}$. The original unimodularity also follows in these coordinates.
Independent sets of five edges must form a connected graph with its
unique cycle odd. Indeed, in each component rank is at most the number
of vertices and a bipartite component loses a dimension. Every component
must therefore contain an odd cycle, and two such components would need
at least six vertices. Expanding off leaves and then around the odd cycle
gives absolute determinant two in $\ZZ^5$, hence one in $L$.
Every edge can be omitted while retaining a spanning set.

A character on $L$ is represented by unit variables $z_i$ up to
simultaneous negation. Indeed one can solve for the cyclic products
$z_i z_{i+1}$ successively with two choices of initial square root.
The sample row in this basis has a short exact description.
\begin{center}
\begin{tabular}{lrr}
\toprule
exponent in $L$&number&weight $120 M$\\
\midrule
$0$&1&30\\
$\pm p_{ij}$ for $i<j$&20&3\\
$e_i-e_j$ for $i\ne j$&20&1\\
$\pm(\one-e_i)$&10&1\\
\bottomrule
\end{tabular}
\end{center}
Here densities are normalized relative to the lattice. For a direct
small verification, pull these 51 entries back to the cyclic basis,
add each of the $3^5$ vectors $Db$ in \eqref{eq:tri}, round by $L_b$,
and accumulate the weights. The four output weights per site are
$7290,729,243,243$, respectively, with total $29160$. This is the
stationarity test of Section~\ref{ii:sec:sample}, reproduced by
\mname{Columns/exception.py}.

Write $u_e=z_i z_j$ for $e=\{i,j\}$, $q_i=\prod_{j\ne i}z_j$,
$T=\sum_e u_e$, $T_i=\sum_{e\ni i}u_e$. Then
\[
 F=120P_\calR=30+2\Re\sum_{i<j}z_i\overline{z_j}
                    +6\Re T+2\Re\sum_i q_i .
\]
Set $f_e=1+u_e$, $g_i=1-q_i$, $S=\sum_e f_e$ and
$t_i=\sum_{e\ni i}f_e$.
\begin{prop}\label{prop:gram}
There is an exact square decomposition
\begin{align}
24 F={}&3\sum_i\left|4g_i-\sum_{e\not\ni i}f_e\right|^2
       +8\sum_e|f_e|^2+|S|^2+\sum_{i<j}|t_i-t_j|^2 .
\label{eq:gram}
\end{align}
The sole zero is the character taking value $-1$ on every column.
It is a nondegenerate quadratic minimum.
\end{prop}
\begin{proof}
Let $b_i=T-T_i$. Among the six edges avoiding $i$, taking the
complementary edge gives $q_i\overline{b_i}=b_i$. Thus
\[
 \sum_i|2+4q_i+b_i|^2=100+\sum_i|b_i|^2
           +16\Re\sum_i q_i+36\Re T .
\]
Use $\sum_i T_i=2T$ to get $\sum|b_i|^2=|T|^2+\sum|T_i|^2$ and
$\sum_{i<j}|t_i-t_j|^2=5\sum|T_i|^2-4|T|^2$.
Finally $\sum|T_i|^2=20+6\Re\sum_{i<j}z_i\overline{z_j}$.
Substitution proves \eqref{eq:gram}.

At a zero each $z_i z_j=-1$, forcing all $z_j$ equal to $\sqrt{-1}$ or all
equal to $-\sqrt{-1}$. These give
the same character of $L$, and all squares vanish there. For small
angular perturbations $h_i$, the quadratic part of the edge squares
is $\sum_{i<j}(h_i+h_j)^2$, positive definite. The remaining squares
contribute nonnegative quadratic forms.
\end{proof}
In particular this example cannot supply a strictly negative value.
The identity and its equality condition have a separate Lean proof
in \mname{supplement/Gram.lean}.

\subsection{Lifting binary equivalences}\label{sec:lifting}
The support of a totally unimodular block is its reduction modulo
two. Any two totally unimodular signings of the same support differ
by row and column signs. To prove this, regard the nonzero positions
as edges of a bipartite graph. An induced cycle selects a submatrix
with exactly two nonzero determinant terms. The two must cancel in
each signing. The product of the entrywise sign ratios along the cycle
is consequently one. Splitting at chords gives this for every cycle.
Propagate signs along a spanning forest to factor the ratios into
endpoint signs. In the block with identity columns, row signs can be
absorbed by resigning basis columns.

Consequently a binary linear isomorphism of the column multisets lifts
to a lattice equivalence up to column signs. Use the image of a basis
as the second basis, which is legal since reduction preserves bases,
and apply the preceding sign argument. This also shows why a search
for signings can extend just one valid signing of each prefix. Any
extension of an alternative signing can be switched to the chosen
one. For each new column test all signs up to its overall sign and
all new maximal minors. Repeats may use the same signs.

\subsection{Equivalence among series extensions}
The map
\[
 L/2L\longrightarrow \FF_2^6/\langle\one\rangle,\qquad
 x\longmapsto \left[\left(\tfrac12\sum_i x_i\bmod2,\ x\bmod2\right)\right]
\]
is an isomorphism. Its kernel before quotienting $L$ is $2L$, since
the last five bits cannot all be odd. It sends the ten edges to the
ten complementary pairs of triples in six points. Permuting those
points gives binary automorphisms, hence signed lattice equivalences.
This is the entire automorphism group on the ten columns. In fact
parity is the unique linear functional equal to one on all columns
since they span. Of the sixteen odd classes, the six missing ones
are singleton classes. Any automorphism permutes these, and their
images determine the linear map. The action is transitive on ordered
pairs of distinct columns. Fixing one partition, every other partition
has a triple meeting a chosen first side in one point and the other
side in two, with nine possibilities.

Since $D=D^t$, the dual of $\calR$ is equivalent to $\calR$. A
series split duplicates the corresponding dual element. Hence all
minimizers of Theorem~\ref{thm:table} in dimension $d\ge5$ can be
parametrized by assigning positive integers summing to $d+5$ to the
ten complementary pairs, modulo this $S_6$ action. These data are
complete since simplification and multiplicities are intrinsic to
the dual. For instance there is just one class each at ranks five
and six, and two at rank seven.

\section{Sharp bounds through excess five}\label{sec:throughfive}
\subsection{Generating the short list}
For a simple dual of rank $c$ keep the identity basis and record each
other column as a binary integer in $[1,2^c-1]$. These columns are
distinct with at least two set bits. Starting with the empty word of
nonbasis columns, add each allowed point once per extension step.
Keep precisely the words admitting a totally unimodular signing, as
in Section~\ref{sec:lifting}. For equivalence take the orbit under
sorting, adjacent basis permutations and basis exchanges. On exchanging
$e_i$ with $a$ having bit $i$ set, the departing column has new
coordinates $a$. Every other column $x$ becomes
\[
                      x+x_i(a+e_i)\quad\text{over }\FF_2 .
\]
These operations suffice. Any two bases are connected by exchanges,
since an incoming member of the target basis can replace a current
basis member outside the target in its expansion. The two ordered
bases are then related by permutations.

Keep intermediate words even if there are coloops. Removing one
nonbasis point from any desired word gives an admissible parent, and
moving the parent to the chosen representative also carries the deleted
point to a permissible added point. Induction therefore proves complete
coverage. At output require that no row of the dual block is zero,
and pass to the primal by transposing. The search ends on the first
empty level. The counts from \mname{Columns/cores.py}, by primal
dimension starting at one, are as follows.
\begin{center}
\begin{tabular}{cl r}
\toprule
$c$&numbers by dimension&total\\
\midrule
1&none&0\\
2&1&1\\
3&1,\ 1,\ 1&3\\
4&1,\ 3,\ 3,\ 2,\ 2,\ 1&12\\
5&1,\ 4,\ 9,\ 14,\ 15,\ 10,\ 7,\ 2,\ 1,\ 1&64\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The small cases and the sharp matrices}
At excess one the terminal list is empty and \eqref{eq:series}
gives $P=1$. At excess two and three the following are the four
normalized identities, in the bases selected by the enumeration.
Write $u,v,w$ for unit variables.
\[
\begin{array}{cccl}
\toprule
 c&d&&\text{sample identity}\\
\midrule
 2&1&& 8P=4+|1+u|^2\\
 3&1&& 6P=2+|1+u|^2\\
 3&2&& 24P=8+|2+u+\overline v|^2\\
 3&3&& 24P=8+|1+\overline u+v+w|^2\\
\bottomrule
\end{array}
\]
At $c=3$ the last two blocks following the identity have columns
$(1,1),(1,0),(0,1)$ in dimension two and $(1,1,0),(1,0,1),(0,1,-1)$
in dimension three.
These expansions follow by the finite stationary test. The displayed
squares can all vanish.

For the next two rows of \eqref{eq:gap} let $E_c=[I_d\mid A_c]$, with
\begin{equation}\label{eq:tight}
 A_4^t=
 \begin{pmatrix}
 1&1&0&0&1\\
 1&0&1&0&1\\
 0&1&0&1&1\\
 0&0&1&1&1
 \end{pmatrix},\quad
 A_5^t=
 \begin{pmatrix}
 1&1&0&0&1&0&0\\
 1&0&1&0&1&1&0\\
 0&1&0&1&0&-1&1\\
 0&0&1&1&0&0&1\\
 0&0&0&0&1&1&-1
 \end{pmatrix}.
\end{equation}
The dimensions are five and seven respectively. Put
$\zeta=e^{\pi i/4}$, and take
\[
 a_4=(4,4,4,4,4),\qquad a_5=(3,5,3,5,4,3,4).
\]

\begin{lem}\label{lem:active}
The minima of $P_{E_4}$ and $P_{E_5}$ are $1/8$ and
$(7-\sqrt2)/60$. The minimizing characters are precisely
$\zeta^{a_c}$ and its conjugate, which coincide for $c=4$. All other
cores of the same respective excesses, except $\calR$, have symbol
strictly above $1/8$ and $7/75$ respectively.
\end{lem}
\begin{proof}
We give details of the finite proof so the numerical method used
to find the certificates can be discarded. All data and checks for
this lemma are in \mname{companion/Margins}. Write
$HP=\sum w_kz^k$ for the integer row of Section~\ref{ii:sec:sample}.
For a finite exponent list $S$ write $v(z)=(z^s)_{s\in S}$ as a column.
The certificates for $E_c$ give a positive integer $l$ and a real
symmetric matrix $G$ over $\ZZ[\sqrt2]$ with
\begin{equation}\label{eq:gs}
 lH(P(z)-\lambda_c)=v(z)^*Gv(z),\qquad
 \lambda_4=\tfrac18,\quad\lambda_5=(7-\sqrt2)/60 .
\end{equation}
Equality is checked by accumulating each entry at the corresponding
exponent difference and matching every Laurent coefficient. The choice of
orientation for the difference has no effect because $G$ is symmetric.

\begin{center}
\begin{tabular}{c r r r r}
\toprule
list&$H$&$|S|$&rank&omitted labels\\
\midrule
$E_4$&384&33&32&$0$\\
$E_5$&1920&65&63&$0,e_1$\\
\bottomrule
\end{tabular}
\end{center}
The matrix kills both the real and imaginary parts of
$v(\zeta^{a_c})$. Twice these vectors have entries in $\ZZ[\sqrt2]$.
The first vector for $E_4$ and both for $E_5$ are independent on the
omitted labels. An exact test of all leading minors on the complementary
principal submatrix proves it positive definite. To see the implication,
subtract a kernel combination from any vector to set the omitted
entries to zero. Its quadratic form is unchanged. This proves positive
semidefiniteness and exhausts the kernel.

For reproducibility, with previous pivot $p=1$ initially and current
diagonal pivot $a$, update each trailing entry by
\[
                 m'_{ij}=(a m_{ij}-m_{it}m_{jt})/p
\]
at step $t$, then set $p=a$. These are the bordered minors of the
initial matrix adjoining row $i$ and column $j$ to the first $t$ rows
and columns, by the two-by-two determinant identity for Schur
complements. Thus the pivots are the leading minors. The checker
requires exact division in both integer coordinates, using the
conjugate and norm of the divisor. The sign of $x+y\sqrt2$ for opposite
signs is determined by comparing $x^2$ and $2y^2$.

The label $0$ fixes the coefficient of the cosine vector to be one.
For $E_4$ this determines the character by the coordinate labels.
For $E_5$ the labels $\pm e_1$ imply that the sine coefficient is
purely imaginary, and its modulus must be one since $z_1$ is a unit
and $\sin(3\pi/4)\ne0$. The other coordinate labels then give exactly
the two stated characters. For example the eight weight totals at
$a_5\cdot k$ modulo eight are
\[
              (496,176,192,208,272,208,192,176),
\]
which directly give $(224-32\sqrt2)/1920$.

For each of the 73 strict cases use an integer triangular matrix $T$
and integer scale $l$. Form the residual
\[
 \sum_k r_kz^k=l^2 HP(z)-\norm{T^t v(z)}_2^2 .
\]
A single integer comparison
\begin{equation}\label{eq:residual}
           r_0-\sum_{k\ne0}|r_k|> l^2 H\gamma
\end{equation}
proves $P>\gamma$. All 11 remaining cases at $c=4$ pass for $\gamma=1/8$.
All 62 remaining nonsingular cases at $c=5$ pass for $\gamma=7/75$.
Since $\sqrt2>7/5$, this last bound is strictly larger than $\lambda_5$.
The only omitted case is identified by a binary basis exchange with
$\calR$ and handled in Proposition~\ref{prop:gram}.
\end{proof}

\barhead{How the matrices were found}
The affine conditions on a Gram matrix prescribe sums over equal
exponent differences. Orthogonal projection changes each entry of one
such class by the same correction. For the second projection, impose
the proposed kernel, diagonalize on its orthogonal complement, and
raise small eigenvalues to a common positive floor. Iterating the
average of the identity and the composition of the two reflections
usually found a usable approximate matrix. For strict cases round a
triangular factor and pay the entire coefficient error in
\eqref{eq:residual}. In an equality case round the entries and solve
the remaining affine and kernel equations together over $\FK$.
The supplied witnesses make convergence of the search irrelevant
to the proof.

This proves Theorems~\ref{thm:excess} and~\ref{thm:margin} through
excess five. Indeed deleting a zero after a series contraction lowers
the excess and leaves the range unchanged, and the positive bounds
decrease strictly with excess. In a singular case at excess five no such
deletion could have occurred. It follows already that in dimensions
$d\ge5$ the minimum is $d+5$, with precisely the series extensions
of $\calR$ as extremizers.

\section{One more unit of excess}\label{sec:six}
Here we pass directly to maximal simple duals. Lemma~\ref{lem:projection}
makes this sufficient for a universal lower bound. The restrictions
of a singular maximum require special care to obtain a \emph{positive}
margin when they cease to be singular.

\subsection{Checking a complete cover}
Identify the nonzero vectors in $\FF_2^6$ with integers from 1 to 63
using the six bits. Beginning with the six unit vectors, consider
adding a vector not yet present. We use only the following two
obstructions to a totally unimodular signing. Contract three independent
members to get rank three, or two to get rank four. In the quotient,
respectively, the following are forbidden.
\begin{itemize}
 \item All seven nonzero points in rank three.
 \item Seven points in an affine layer $h(x)=1$ of rank four for a
 nonzero linear functional $h$.
\end{itemize}
For the first assertion, sign the three weight-two columns relative
to the identity basis. The $2$-rowed minors against the weight-three
column force their signs to agree with that column on their support,
up to reversal. Switching rows gives the three unsigned pairs, with
determinant of absolute value two. For the second, the seven points
are the binary dual of the first configuration. In fact the transpose
of the nonbasis block of all seven nonzero three-bit vectors, appended
to an identity of size four, consists with that identity of seven
odd-weight points. All such seven-point layers with one point omitted
are equivalent, by choosing a basis for the kernel of $h$ and the
omitted point as an affine origin. Unimodularity passes to the indicated
contractions, restrictions and duals by the basis formula. This proves
both obstructions without needing a converse classification theorem.

The certificate \mname{DualCoverage/coverage.txt} gives, for each
support on a line, one token for every missing point in increasing
order. A token either exhibits one of these contractions or gives six
basis images for a binary invertible map of the enlarged set to another
line. A terminal line has no legal additions and includes signs for
every column. The verifier tests every maximal minor there. The start
support is present, every image is present, and all lines are reached.
Extension increases cardinality, so every line is also a restriction
of a signed terminal. Conversely every desired support can be built
up from its basis and carried along the listed maps, since neither
obstruction can occur. A useful distinctness test associates to each
point the sorted list of sizes of affine layers through it, counting
all $h$ with $h(x)=1$. The multiset of these lists separates all
634 supports in this particular cover.

\begin{center}
\begin{tabular}{lr@{\qquad}lr}
\toprule
extension check&number&terminal size&number\\
\midrule
invertible map&11,913&12&1\\
rank-three obstruction&7,351&15&8\\
rank-four obstruction&12,862&16&1\\
all extensions&32,126&21&1\\
\bottomrule
\end{tabular}
\end{center}
There are eleven terminals and 103,236 checked signed maximal minors.
In particular no maximality or enumeration result external to the
certificate is used.

\subsection{The eleven terminals}
Ten have positive margin strictly greater than $1/48$. To describe
the remaining one choose a distinguished $v=e_1$ in $\calR$. Split
$v$, then duplicate the additional axis. In coordinates taking $(v,1)$
as the first basis vector, write the resulting list as
\begin{equation}\label{eq:Y}
 \calY=[I_6\mid (D_1,-D_{11}),\ldots,(D_5,-D_{15}),e_6] ,
\end{equation}
where $D_{1j}$ denotes the first entry of column $D_j$. The dual
binary support of this matrix maps to
\[
         \{1,2,3,4,8,13,16,21,32,41,49,61\}
\]
by sending the six basis points in order to $(4,8,49,41,13,2)$.
This is the terminal of size twelve.

There are two particular contractions of $\calY$ that we will need.
Contracting the distinguished lifted column gives $\calR$ with that
column duplicated, denoted $\calD$. To see this just forget coordinate
one in \eqref{eq:Y} and use the negative last coordinate as the new
first. Contracting any one of the other nine original columns gives
a single further class represented by forgetting coordinate two. Indeed
the stabilizer of $v$ is transitive on the other nine. If $T$ sends
$v$ to $\sigma v$ with sign $\sigma$, then $\operatorname{diag}(T,\sigma)$
acts on the split configuration before the change to \eqref{eq:Y}.

Here is the complete finite test in \mname{companion/Six}. Use the
binary state method \eqref{eq:binary}, with all row sums normalized
to $46080=64\cdot720$. Test strict inequalities by \eqref{eq:residual}
and the two equalities by \eqref{eq:gs}, with the indicated minima,
using integer matrices. The verification of a matrix of rank one
less than its size consists of an exact kernel equation and positive
leading minors after dropping the last index.
\begin{center}
\begin{tabular}{lrrl}
\toprule
primal case&dimension&matrix size&conclusion\\
\midrule
$\calY$&6&73&rank 72, minimum 0\\
$\calD$&5&51&rank 50, minimum $1/48$\\
ordinary contraction&5&43&$P>1/48$\\
eight size-15 terminals&9&\multicolumn{1}{r}{157 to 211}&$P>1/48$\\
size-16 terminal&10&209&$P>1/48$\\
size-21 terminal&15&603&$P>1/48$\\
\bottomrule
\end{tabular}
\end{center}
For $\calY$ the kernel generator has entry
$(-1)^{s_1+\cdots+s_5}$ at exponent $s$, and for $\calD$ the same
expression uses all five coordinates. The exponents include zero and
every unit vector. Thus the unique minimizing characters are
$(-1,-1,-1,-1,-1,1)$ and $(-1,-1,-1,-1,-1)$ respectively. In particular
the first is trivial exactly on the two parallel columns of $\calY$ and
takes value $-1$ on the ten others. In the second case every column
takes value $-1$. Both minima have positive definite Hessian. Indeed
the derivative of the monomial vector in a null direction of the
Hessian must lie in the one-dimensional kernel. Its constant entry
vanishes, and then its coordinate entries force the direction to vanish.

\subsection{Passing down to all restrictions}
A core dual of rank six is carried into one of the eleven terminals.
If its terminal is nonsingular, Lemma~\ref{lem:projection} gives the
strict margin immediately. Suppose it is a proper rank-six restriction
of the dual of $\calY$. It must drop at least one of the ten original
members. Dropping both parallel primal columns is forbidden since the
contracted set must be independent. Dropping just one makes the other
a loop after contraction, whereas our primal core is loopless.
After first contracting an original member we are thus in one of the
two single contractions just checked. The lower bound $1/48$ holds
for every further restriction. Equality in $\calD$ is lost at any
further contraction because the minimizing character is nontrivial
on every column and the projected torus is compact. This proves the
core assertions including uniqueness of the equality class.

Finally return to series pairs. A reduction from excess six to excess
five can preserve singularity only when the smaller list is a series
extension of $\calR$. Reversing the zero deletion appends a direct
summand $\calU$, and the splits in the $\calR$ factor commute with
appending that summand. This gives exactly the second family at
excess six, in addition to the extensions of $\calY$. Any drop in
excess that ends in a nonsingular list gives a strictly larger positive
margin by \eqref{eq:gap}. This finishes the proofs of
Theorems~\ref{thm:excess} and~\ref{thm:margin}.

\section{What the zero does to bounded data}\label{sec:bounded}
In the five-dimensional example \eqref{eq:ten} the entire bounded
nullspace of the convolution consists of multiples of
$k\mapsto(-1)^{\sum k_i}$. On $\calY$ use the same expression on the
first five coordinates. Each series split or independent tent
factor adds a free integer argument to a bounded multiplier of
the character, in the corresponding product coordinates. Hence
all null arrays on these families are obtained by taking an arbitrary
bounded function of the extra indices times the indicated alternating
array.

Here is a direct justification of the assertion about a single
frequency. A bounded array $b_k$ defines a distribution on the torus
by pairing it with Fourier coefficients of smooth test functions.
For example use $\Lambda(f)=\sum_k b_k\widehat f(k)$. This is bounded
by a constant times a $C^m$ norm for $m>d$ by integration by parts,
choosing a coordinate with largest frequency. If the convolution
vanishes, then $\Lambda(Pf)=0$ by symmetry, so the distribution
vanishes on any function supported away from the sole zero $\xi$.
If all derivatives of $f$ through order $m$ vanish at $\xi$, multiply
by a smooth cutoff supported within distance $2\epsilon$ and equal
to one within $\epsilon$. The value of $\Lambda$ is unchanged. Taylor's
estimate for derivatives of $f$ and the cutoff derivative bounds
$O(\epsilon^{-j})$ make the product tend to zero in $C^m$. Thus
$\Lambda$ is a linear functional of the finite jet at $\xi$. Testing
on monomials gives $b_k$ equal to a polynomial in $k$ times $\xi^k$.
A polynomial bounded on $\ZZ^d$ is constant, by varying one coordinate
at a time. Formula \eqref{eq:series} proves the remaining assertions
one slice at a time. For bounded splines the independence and recovery
argument of Part~I identifies this coefficient nullspace with the
space of bounded splines whose samples all vanish.

\section{Four dimensions}\label{sec:four}
The excess reduction is strongest in high dimension. In rank four
a different enumeration over the fifteen nonzero binary points
gives a short route all the way to the exact threshold.

\subsection{Coverage with multiplicities}
Consider all $2^{15}$ subsets. Reject subsets annihilated by a nonzero
linear functional. Reject those having at least seven points on any
affine layer $h=1$, or giving all seven nonzero points after contraction
of one point $v$ already present. The latter check just asks if each
of the seven pairs $\{x,x+v\}$ outside $\{0,v\}$ meets the support.
These rejections are necessary by the two obstructions used in rank six.

Take orbits of the remaining supports under $\GL_4(\FF_2)$ by choosing
the four independent basis images in order. There are
$15\cdot14\cdot12\cdot8=20160$ such maps. At the resulting seventeen
supports, assign multiplicity at least two to each coloop of the
support and at least one to each other point. This is exactly the
no-coloop condition for the multiset. Mod out by the stabilizer
of the support, using all weak compositions of the excess over
these lower bounds. No sufficiency theorem on excluded minors is
needed. Each retained multiset in our range has a submitted signed
representative whose maximal minors are checked directly. The
signing argument in Section~\ref{sec:lifting} proves that this test
loses no inequivalent cases.

\begin{center}
\begin{tabular}{crrrrrrr}
\toprule
$N$&5&6&7&8&9&10&11\\
classes&1&5&14&38&88&188&376\\
\midrule
$N$&12&13&14&15&16&17&total\\
classes&722&1,316&2,324&3,971&6,590&10,660&26,293\\
\bottomrule
\end{tabular}
\end{center}

\subsection{A verification that does not require the producer}
For each submitted representative, the table in \mname{FourTable}
contains a positive integer weight at one site of every pair $\{k,-k\}$
in the nonzero support, including zero once. Reversing individual
columns preserves the law. The verifier \mname{Four/verify.py} expands
the reflected weight, validates the column geometry, proves the
trisection identity and checks the orbit coverage against
\mname{MatroidCount/rank4.py}. Altogether it checks 7,186,081 nonzero
samples. The integer recurrence used to produce the table is optional.
The four singular lists at the threshold can also be checked directly,
as follows.

\begin{prop}\label{prop:four}
In dimension four the only singular lists with $N\le17$ are the four
listed in Section~\ref{sec:all}. Each takes a strictly negative value.
\end{prop}
\begin{proof}
The four lists are circuits on five directions, with multiplicities.
Choose the four repeated directions as basis and change signs to make
the single remaining direction their sum. All four-element subsets
of the five directions are bases. The distinct multisets of
multiplicities are invariants. In this basis put
$z_j=(1+i y_j)/(1-i y_j)$ for real $y_j$. The exact evaluations are
\begin{center}\small
\begin{tabular}{lll}
\toprule
axis multiplicities&$(y_1,y_2,y_3,y_4)$&$P(z)$\\
\midrule
$(3,3,4,6)$&$(11/10,11/10,4/3,2)$&$-31279301/321434831250$\\
$(3,3,5,5)$&$(1,1,2,2)$&$-34843/506756250$\\
$(3,4,4,5)$&$(6/5,3/2,3/2,2)$&$-19212911/34879264420$\\
$(4,4,4,4)$&$(3/2,3/2,3/2,3/2)$&$-832926008/583247465515$\\
\bottomrule
\end{tabular}
\end{center}
One evaluation uses the verified weight table and the actual signed
basis change by Cramer's rule. A separate calculation in
\mname{FourPilot/check\_four.py} uses the centered univariate density
$B_m$ for $m$ intervals. Inclusion-exclusion on a cube, then
differentiation of the distribution function, gives
\begin{align*}
 B_m(t)&=\frac1{(m-1)!}\sum_{j=0}^m(-1)^j\binom mj(t+m/2-j)_+^{m-1},
 \\
 P(z)&=\int_{-1/2}^{1/2}\prod_{r=1}^4
                 \sum_{k\in\ZZ} B_{m_r}(k-t)z_r^k\,dt .
\end{align*}
On $0<t<1/2$ the included powers are fixed and the two half intervals
give conjugate integrals, so rational polynomial integration suffices.
In the symmetric case $y_j=y$, $w=y^2$ one finds
\begin{align*}
 1621620(1+w)^8P={}&1621620+4324320w+2594592w^2-2086656w^3\\
   &-2584582w^4-393900w^5+272079w^6+66379w^7+7204w^8 .
\end{align*}
The numerator has two sign changes. Its signs at $1,2,3$ are $+,-,+$,
so the two positive roots are simple. There is also a direct Lean
proof for this symmetric list using $z_j=(-5+12i)/13$,
including existence of a bounded nonzero real spline vanishing at
every lattice point.

For the other 26,289 lists the integer positivity procedure below
terminates with 2,232,781 successful terminal tests and maximum
subdivision depth 16. This proves positivity over the whole torus
and completes the finite proof.
\end{proof}

The result in Part~I, Proposition~\ref{prop:four} and
Theorem~\ref{thm:excess} now prove Theorem~\ref{thm:table}. The
ten-column claim follows since $d+5=10$ only at $d=5$, where no
series split has been used.

\section{Finite periods cannot see the first two failures}
The type of singularity changes with dimension. In \eqref{eq:ten}
an array of period two already detects it. For the seven extremal
circuits in dimensions three and four every finite periodic problem
remains invertible, even though the bounded problem has a large kernel.
We prove this with a small calculation independent of the large tables.

\begin{thm}\label{thm:periods}
For each of the seven circuits in Section~\ref{sec:all} the torus zero set contains
a smooth hypersurface patch and no torsion point. The bounded real
sample kernel contains a continuum of linearly independent elements.
On every finite quotient of the lattice the sample convolution is
invertible. On $(\ZZ/n\ZZ)^d$ its inverse has $\ell^2$ operator norm
at least a positive constant times $n^{3/2}$ for all sufficiently large
$n$, and at least a positive constant times $n^2$ along a subsequence.
The constants may depend on the circuit.
\end{thm}

\begin{proof}
Use the basis of repeated directions and write $z_j=(1+i y_j)/(1-i y_j)$.
For the first three cases take $a=(2,5/2,5/2),(2,2,3),(2,5/2,5/2)$,
respectively. For the other four take the four $y$-vectors of
Proposition~\ref{prop:four}. On the path $y=a\sqrt u$ clear the product
of $(1+a_j^2u)^{\lfloor m_j/2\rfloor}$, where $m_j$ is the axis
multiplicity. This gives a real polynomial in $u$ by simultaneous
conjugation. The exponent bound follows from the strict support
$|k_j|<(m_j+1)/2$. The coefficient signs, omitting zeros and reading
from the constant upward in the order of Section~\ref{sec:all}, are
\[
\begin{array}{c@{\quad}llll}
d=3 & \texttt{++++++-{}-++} &\texttt{++++++-{}-{}-++} &\texttt{+++++-{}-{}-++}&\\
d=4 & \texttt{+++-{}-+++} &\texttt{++-{}-+++} &\texttt{+++-{}-+++}&\texttt{+++-{}-{}-+++}.
\end{array}
\]
Each polynomial is negative at $u=1$, where
the corresponding witness is evaluated. There are exactly two sign
changes, so Descartes' rule gives one simple zero in each of $(0,1)$
and $(1,\infty)$. A simple crossing and the implicit function theorem
give a smooth patch. Take a smaller patch disjoint from its complex
conjugate. Each character in it gives the real coefficient array
$\Re(z^k)$, annihilated by the sample operator. Distinct characters
of an abelian group are linearly independent. For example, translating
a shortest nontrivial relation and subtracting a multiple can eliminate
one character but retain another. This proves independence of these
real arrays, hence of the associated splines by Part~I.

\barhead{Excluding finite characters}
In all seven cases the symbol is strictly positive whenever
$|y_j|\le1/2$ for \emph{any} basis index $j$, without restriction on
the other variables. Here and for the sign list above the certificate
is \mname{companion/periods.py}. It forms the weights directly by
the truncated-power integral of Proposition~\ref{prop:four}, also
valid in dimension three. On each half-interval use $2|t|$ as variable
and integrate the polynomial exactly. It verifies normalization and
nonnegativity. The cleared polynomial of Section~\ref{ii:sec:finite} is
used with homogeneous nonnegative coordinates $(U,V)$ for the absolute
half-angle tangent $U/V$ on each axis. For the restricted coordinate
substitute $(U,2(U+V))$, covering $[0,1/2]$. Bisect projectively with
$(U,U+V)$ and $(U+V,V)$, covering $[0,1]$ and $[1,\infty]$ in the
current chart. The binomial theorem gives both children directly.
A nonnegative coefficient list with positive corners suffices as
before. All strips pass in 1,445 terminal charts with depth at most
seven.

If all coordinates of a zero have finite orders, let $m$ be the order
of one coordinate and $L$ the common least multiple of the orders.
Since the Laurent coefficients are rational, every Galois conjugate
under a unit modulo $L$ is another zero. Reduction from units modulo
$L$ onto units modulo $m$ is surjective by the Chinese remainder
theorem, so a conjugate puts that coordinate at $e^{2\pi i/m}$. Order
one is immediately excluded. For $m\ge7$ we have $\tan(\pi/m)<1/2$,
since $\arctan(1/2)>1/2-1/24>\pi/7$. Hence all coordinate orders
are between two and six.

There are eleven such phases, all powers of a primitive sixtieth
root. Up to simultaneous conjugation, allowing the self-conjugate
first coordinate to retain both choices on the other coordinates,
it suffices to check $6\cdot11^{d-1}$ tuples. Substitute powers of
$Z$, reduce exponents modulo 60, and divide by
\[
          \Phi_{60}(Z)=Z^{16}+Z^{14}-Z^{10}-Z^8-Z^6+Z^2+1.
\]
Each of the $3\cdot726+4\cdot7986=34122$ remainders is nonzero.
Irreducibility of the cyclotomic polynomial excludes vanishing.
Finite Fourier diagonalization proves the assertion for every
finite quotient.

\barhead{Instability as the period grows}
Write $f(t,y)=P(e^{2\pi i(t,y)})$ with $y$ the last $d-1$ frequency
coordinates in turns. The least singular value on the periodic grid
is the smallest absolute sample of $f$ on that grid. For every
sufficiently large $n$, choose the largest grid level
$t=j/n\in[0,1)$ whose slice contains a negative value for some real
$y$. Such a level exists by strict negativity on an open set.
The next slice is nonnegative everywhere since the level one
slice is positive. Thus $f(t,\cdot)\ge-C/n$ by a first derivative
bound. There is a point $y_*$ of that slice with $f(t,y_*)=0$, since
putting the first coordinate of $y$ at zero gives positivity.
If $K>0$ bounds the Hessian norm, Taylor's inequality at the step
$-\nabla_y f/K$ gives
$\norm{\nabla_y f(t,y_*)}^2\le2KC/n$.
Rounding $y_*$ to the nearest grid point therefore gives absolute
value $O(n^{-3/2})$.

Finally take the largest first coordinate $t_0\in[0,1]$ of the
compact zero set. At any corresponding $(t_0,y_0)$ the transverse
gradient vanishes, since otherwise the implicit function theorem
would give zeros at larger first coordinates. Infinitely many
denominators $n$ give a rational approximation $j/n$ to $t_0$
with error at most $n^{-2}$, by continued fractions or by taking
multiples of a denominator when $t_0$ is rational. Rounding the
other coordinates to accuracy $O(n^{-1})$ now gives absolute value
$O(n^{-2})$. Taking reciprocals proves both claims.
\end{proof}

\section{Arithmetic of the finite tests}\label{ii:sec:finite}
This section specifies the checks underlying the computational parts.
A real sample row is represented by symmetric integer coefficients
after clearing a common denominator. All checks work with exact
integers and the ordered positive embedding of $\FK$.

\subsection{Trisection by polynomial multiplication}
For row widths $s_i=\sum_a |a_i|$ in the chosen frame, continuity
forces the samples to vanish for $|k_i|\ge s_i/2$. Put
$m_i=\lfloor(s_i-1)/2\rfloor$. Form the Laurent polynomial of the
weights and multiply by
\[
                 \prod_{a\in X}(1+Z^a+Z^{-a}).
\]
The coefficients at $3k$ are exactly the right side of
\eqref{eq:tri}. The program bounds each exponent by $m_i+s_i$ and
uses a mixed-radix index with consecutive radices $2(m_i+s_i)+1$.
The resulting linear index $p(k)$ is injective throughout the
full centered box by successive reduction modulo the radices.

For weights of total $H$ encode the index coefficients as digits
of a single integer in byte-aligned base $B>3^N H$. The whole mass
of every intermediate is below $B$, so no carries occur. Each column
multiplication is a sum of three shifts. In \mname{Four} the initial
exponent offset is $p(m)$, and a factor with $r=|p(a)|$ uses shifts
by $0,r,2r$ digits, increasing the offset by $r$. This keeps the
intermediate digits nonnegative in position. At the end the index to
read is the final offset plus $3p(k)$. Its upper bound is twice
$p(m+s)$, since $3m_i\le m_i+s_i$. Negative requested positions at
a claimed positive site would fail the check. The version in
\mname{Ternary} uses the full fixed offset $p(m+s)$ and shifts in
both directions. Both versions use the proof of stationarity in
Section~\ref{ii:sec:sample}.

\subsection{Strict positivity on the closed charts}
For any symmetric signed coefficients $a_k$, first test
$a_0>\sum_{k\ne0}|a_k|$, an immediate sufficient condition. Drop
axes on which every coefficient has frequency zero. With
$m_j$ now any bound for $|k_j|$, set
\[
 z_j=\frac{1+i y_j}{1-i y_j},\qquad y_j=\sigma_j\frac{t_j}{1-t_j},
 \quad \sigma_j\in\{1,-1\},\qquad 0\le t_j\le1 .
\]
One sign can be fixed by simultaneous conjugation. Clearing
$\prod_j ((1-t_j)^2+t_j^2)^{m_j}$ gives the real polynomial
\[
 \sum_k a_k\prod_j
 (1-t_j+i\sigma_j t_j)^{m_j+k_j}
 (1-t_j-i\sigma_j t_j)^{m_j-k_j}.
\]
The cleared factor stays positive at both ends. In particular
$t_j=1$ includes $z_j=-1$.

For degrees $d_j=2m_j$, the Bernstein basis consists of products of
$\binom{d_j}{h_j} t_j^{h_j}(1-t_j)^{d_j-h_j}$. Before dividing by
the binomials the univariate coefficient comes from
\[
 (1-Y^2)^{m_j-|k_j|}(1+\operatorname{sgn}(k_j)Y)^{2|k_j|}
 \quad\text{at }Y^{h_j},
\]
with phase $(i\sigma_j)^{h_j}$. Odd total degrees cancel by
symmetry. Divide by the binomials using a common scale
$L=\prod_j\operatorname{lcm}_{0\le h\le d_j}\binom{d_j}{h}$.
Each scaled control is bounded in absolute value by
$L\sum_k|a_k|$, by comparing absolute coefficients before division
with those of $(1+Y)^{d_j}$.

Nonnegative controls with strictly positive corner controls imply
strict positivity on the closed cube. At each point at least one
corner basis element is positive. If this test fails, bisect one axis
at its midpoint by the de Casteljau algorithm. On an axis of degree
$d_j$ form the adjacent-sum triangle, retaining the first and last
entry of row $h$ multiplied by $2^{d_j-h}$. In forward and reverse
order these are the two child nets scaled by $2^{d_j}$. This follows
by repeated linear interpolation at $1/2$, or by the binomial theorem.
The checker accepts a subdivision only after \emph{both} children
pass recursively. The dimension order and depth limit affect speed
and possible failure to certify, never validity.

For clarity, the packed implementation in \mname{Columns/sign.py}
represents a signed net by $\sum_\nu c_\nu B^\nu$ for a power of
two $B$. It chooses $B/2$ strictly larger than one plus the above
bound times all possible subdivision factors on a branch. Adding
$\sum_\nu(B/2) B^\nu$ gives ordinary nonnegative digits. Subtract
one in corner positions before checking every top bit. All digits
remain in range, and all top bits are set exactly for the desired
test. To extract a signed slice, mask the biased digits, subtract
the same masked bias, and shift down by the common offset. This last
shift is exact since every term is divisible by the shift factor.
All subsequent linear combinations commute with packing. This explains
why signed internal coefficients cannot create a false certificate.

\subsection{Two additional checks}
As an independent route to the lower bound in dimension three,
\mname{Ternary} uses the same trisection method and a separate
Bernstein implementation. For the four-direction circuits its
representatives are the sorted positive quadruples up to total 21.
For the five- and six-direction graphs it sums the sizes of disjoint
vertex-relabeling orbits at each support size $r$ and total $N$.
The required labeled counts are
$\binom{6}{r}\binom{N-1}{r-1}$. These are exactly the families isolated
in Part~I. The calculation checks 8,455 representatives and
2,152,097 nonzero sample sites, with three negative values and
197,115 terminal charts for the positive cases.

The older test in \mname{Columns} proves $P>1/16$ off the singular
class through excess five. Its four largest cores have Laurent degree
at most one on each axis. On these the real polynomial is affine
in each separate pair $(\Re z_j,\Im z_j)$. The six points
\[
  (\pm56,\pm32)/56,\qquad (0,\pm65)/56
\]
enclose the unit disk. Indeed the supporting inequalities are
$|x|\le1$ and $33|x|+56|y|\le65$. Test $16P-1$ at the product
vertices. Linear interpolation, one axis at a time, proves strict
positivity throughout the product of disks. There are
$2\cdot6^8+6^9+6^{10}=73\,903\,104$ such vertices. For scaled
integer evaluation the absolute contribution of a Laurent monomial
is at most $88^d$ since $|56x|+|56y|\le88$ at each vertex. This
gives the packed digit bound in \mname{Columns/polygon.py}. This
check provides redundancy for the sharper factorization proof.

\section{A separate sharp statement at fixed total size}
There is also an optimum with $N$ itself fixed and the dimension free.
This is a different optimization from \eqref{eq:gap}.
\begin{prop}\label{prop:size}
For a nonsingular list of length $2\le N\le10$, the best possible
lower bound is attained in rank one. Every list of higher rank has
a strictly larger minimum. The values $\beta_N$ are
\[
\begin{array}{c@{\quad}ccccccccc}
\toprule
N&2&3&4&5&6&7&8&9&10\\
\midrule
\beta_N&1&1/2&1/3&5/24&2/15&61/720&17/315&277/8064&62/2835\\
\bottomrule
\end{array}
\]
\end{prop}
\begin{proof}
In dimension one the same sample test gives the row $w$ for $N$
unit columns. Write $u=(1+\cos\theta)/2$. Use the recurrence for
$T_k(\cos\theta)=\cos(k\theta)$ to expand
$w_0+2\sum_{k\ge1}w_k T_k(2u-1)$. Its coefficients are all strictly
positive through its degree, and the constant term divided by
$\sum w_k$ gives the displayed values. Thus $u=0$ attains the
minimum, uniquely except at $N=2$ when the polynomial is constant.

In higher ranks, \mname{Columns/lists.py} enumerates all nonzero
nonbasis columns with repetition in binary dimension
$r\le N/2$, requiring no zero row. Use the orbit and signing argument
of Section~\ref{sec:throughfive}, adding the dual for $2r<N$.
Loop and coloop conditions are interchanged by duality, so this
covers all ranks. At fixed $r$ with $k=N-r$ extra columns, the
number of sorted words before orbit reduction is checked against
\[
        \sum_{i=0}^r(-1)^i\binom ri\binom{2^{r-i}-2+k}{k}
\]
by inclusion-exclusion. The numbers of signed classes over all ranks,
including the exceptional list, are respectively
\[
             1,\ 2,\ 4,\ 8,\ 20,\ 42,\ 108,\ 284,\ 803 .
\]
The sample and Bernstein tests in \mname{Columns/verify.py} apply
to $P-\beta_N$ after clearing the denominator. There are 42,903
successful terminal tests of depth at most seven. The unique excluded
list is identified by its binary orbit in \eqref{eq:ten}.
\end{proof}

\barhead{Verification scope}
Run \mname{python3 -ISB verify.py --full} from the package root
with Python 3.10 or later. The four-dimensional count, lower bounds,
Gram data, minimality statements and classification here use
mathematical reductions and exact computational certificates. The
separate Lean files prove the four-dimensional existence example
and the five-variable identity with its zero criterion. They do
not formalize the enumeration or the two sample-state algorithms.
The \href{https://github.com/DamienHarry/root-splines/blob/v1.1.0/VERIFY.md}{verification guide}
distinguishes the source build from the computations. Paths to the
finite data and tests in Part~II are relative to \mname{companion/}
unless they include an explicit top-level directory.

\appendix

\section{A direct argument for triangles}\label{app:tri}
For completeness we prove the low-dimensional fact used in the parity
classification. Let
\[
 F_n(t,x)=\sum_{j\in\ZZ}B_n(j-t)e^{2\pi i j x}.
\]
For $0<t<1/2$ and $0<x\le1/2$ we claim that $F_n$ is nonzero,
its argument $\phi_n$ lies in $[0,2\pi xt)$, and its modulus decreases
weakly in $t$. At $x=0$ it equals one by partition of unity.
For $n=1$ the claims follow directly. For $n\ge2$ use the absolutely
convergent Fourier series
\[
 e^{-2\pi ixt}F_n(t,x)=\sum_{k\in\ZZ}S(x+k)^n e^{2\pi i k t}
\]
obtained by unfolding. Write $a=\sin(\pi x)/\pi>0$. Pair $k,-k$.
The negative imaginary part of the left side divided by $a^n$ is
\[
 \begin{cases}
 \displaystyle\sum_{k\ge1}((k-x)^{-n}-(k+x)^{-n})\sin(2\pi kt),&n\text{ even},\\[3pt]
 \displaystyle\sum_{k\ge1}((k-x)^{-n}+(k+x)^{-n})\sin(2\pi k(1/2-t)),&n\text{ odd}.
 \end{cases}
\]
Both expressions are positive. Each coefficient is the integral of
$e^{-ks}s^{n-1}(e^{xs}\mp e^{-xs})/(n-1)!$ over $s>0$ with the indicated
sign. The sum of these positive coefficients is finite, and
$\sum_{k\ge1} e^{-ks}\sin(k\theta)=
 e^{-s}\sin\theta/(1-2e^{-s}\cos\theta+e^{-2s})>0$
for $0<\theta<\pi$.

The moving average derivative gives, on the open half interval,
\[
 \partial_t F_n(t,x)=(e^{2\pi i x}-1)\overline{F_{n-1}(1/2-t,x)}.
\]
This uses $F_j(t+1,x)=e^{2\pi i x}F_j(t,x)$ and
$F_j(-t,x)=\overline{F_j(t,x)}$. By induction the derivative has
argument $\pi/2+\pi x-\phi_{n-1}(1/2-t,x)\in[\pi/2,\pi]$.
As $F_n(0,x)$ is real, $\Im F_n(t,x)\ge0$. The negative rotated
imaginary part just proved implies $\Re F_n(t,x)>0$ and
$\phi_n(t,x)<2\pi xt$. This includes the endpoint $x=1/2$, where
$F_n$ is real. The derivative of $|F_n|^2$ is
\[
 -4\sin(\pi x)|F_n(t,x)|\,|F_{n-1}(1/2-t,x)|
 \sin(\pi x-\phi_n(t,x)-\phi_{n-1}(1/2-t,x))\le0
\]
by the two argument bounds. In particular $F_n(0,x)>0$ by continuity
for $n\ge2$, giving the univariate assertion. For $n=1$ the sample
sequence is the unit impulse.

For a unimodular triangle choose directions $e_1,e_2,\mathbf1$, and
represent the two frequencies $x_1,x_2$ in $[-1/2,1/2]$. Take $x_3$
in the same interval so that $x_1+x_2+x_3$ is integral.
Conditioning on the diagonal variable, splitting it as $t+k$ and
using the shift identity above gives
\[
 P(x_1,x_2)=2\Re\int_0^{1/2}\prod_{j=1}^3 F_{n_j}(t,x_j)\,dt .
\]
The sum of positive $x_j$ and the sum of magnitudes of negative $x_j$
are each at most one. For total zero one sign occurs at most once,
and for total $1$ all are nonnegative, with the reflected case for $-1$.
Thus the product is $R(t)e^{iA(t)}$ with $R>0$ nonincreasing and
$|A(t)|<2\pi t$, by conjugation for negative frequencies.
For $0<t<1/4$ and $s=1/2-t$, we have $|A(t)|<\pi/2$ and
$|A(s)|<\pi-|A(t)|$. Consequently
\[
 R(t)\cos A(t)+R(s)\cos A(s)
 \ge R(s)(\cos A(t)+\cos A(s))>0.
\]
This proves the triangle assertion by integration.


\begin{thebibliography}{9}\fontsize{9.45}{11.25}\selectfont
\setlength{\itemsep}{1.7pt}\setlength{\parsep}{0pt}
\bibitem{var} C. de Boor, K. H\"ollig and S. Riemenschneider,
 \href{https://www.math.bas.bg/mathmod/Proceedings_CTF/CTF-1984/files_CTF-1984/CTF-1984-254-259.pdf}{\emph{On bivariate cardinal interpolation}},
 Constructive Theory of Functions, Varna 1984, 254--259, especially p.~256.
\bibitem{biv} C. de Boor, K. H\"ollig and S. Riemenschneider,
 \emph{Bivariate cardinal interpolation by splines on a three-direction mesh},
 \href{https://doi.org/10.1215/ijm/1256045495}{Illinois Journal of Mathematics \textbf{29} (1985), 533--566}.
\bibitem{conv} C. de Boor, K. H\"ollig and S. Riemenschneider,
 \emph{Convergence of bivariate cardinal interpolation},
 \href{https://doi.org/10.1007/BF01890030}{Constructive Approximation \textbf{1} (1985), 183--193}.
\bibitem{akr} A. Kravatskiy,
 \href{https://github.com/alexlegeartis/MathNotSlop/blob/52a2f739017ee79a29757a3a0e55cf3380ffd473/results/analysis-and-dynamical-systems/de-boor-hollig-riemenschneider-unimodular-box-spline-symbol/proof.md}{\emph{A unimodular box spline with a vanishing cardinal symbol}},
 public note 1471, Math Not Slop, December 2026.
\bibitem{Pivotto} I. Pivotto,
 \href{https://dspacemainprd01.lib.uwaterloo.ca/server/api/core/bitstreams/3b0dfdeb-463c-447a-b60d-000d04911157/content\#page=24}{\emph{Even Cycle and Even Cut Matroids}},
 Ph.D. thesis, University of Waterloo, 2011, PDF p.~24.
\end{thebibliography}
\end{document}